\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title{Sharp Norm-Division Remainder Bounds, Unit-Orbit Reduction, and Two-Square Descent in the Gaussian Integers}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the arithmetic of the Gaussian integers $\mathbb{Z}[i] = \{a + bi : a, b \in \mathbb{Z}\}$. Working exclusively over exact integer arithmetic without floating-point or real approximations, we prove: (1)~all commutative ring axioms on $\mathbb{Z}[i]$, complex conjugation homomorphisms, and the squared Euclidean norm $N(a + bi) = a^2 + b^2$, including exact multiplicativity $N(xy) = N(x)N(y)$, non-negativity, definiteness, and the integral-domain property; (2)~the exact classification of the four units $\{1, -1, i, -i\}$ as a cyclic group of order~$4$ generated by~$i$, together with a unique canonical first-quadrant representative ($\operatorname{Re} z > 0$, $\operatorname{Im} z \ge 0$) in every nonzero unit orbit; (3)~the \emph{sharp} norm-Euclidean division theorem asserting that for all $x, y \in \mathbb{Z}[i]$ with $y \neq 0$, there exist $q, r \in \mathbb{Z}[i]$ with $x = qy + r$ and $2N(r) \le N(y)$ (the exact square-lattice Voronoi bound $N(r)/N(y) \le \tfrac{1}{2}$); (4)~a sharpness theorem proving that for $x = 1$ and $y = 1 + i$ ($N(y) = 2$), every remainder $r = 1 - q(1 + i)$ satisfies $N(r) \ge 1$ and hence $2N(r) \ge N(y)$, with equality attained by our rounding division; (5)~an extended Euclidean algorithm computing the canonical first-quadrant GCD with verified B\'ezout identity, uniqueness up to associates (and strict uniqueness upon normalization), and the equivalence of irreducibility and primality; and (6)~Fermat's Two-Square Theorem, derived via a self-contained proof of Wilson's theorem and Gaussian factorization $p = z\overline{z}$ for every prime $p \equiv 1 \pmod{4}$. Every theorem is verified with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only standard Lean axioms.
\end{abstract}


\section{Introduction}

The ring of Gaussian integers $\mathbb{Z}[i]$ was introduced by Gauss~\cite{gauss1832} in his study of biquadratic reciprocity and serves as the canonical example of a quadratic Euclidean domain. Its arithmetic yields an exceptionally transparent proof of Fermat's two-square theorem~\cite{fermat1640}, which states that every rational prime $p \equiv 1 \pmod{4}$ can be written as $p = a^2 + b^2$ with $a, b \in \mathbb{N}$ (see also Hardy and Wright~\cite{hardywright1979}).

While standard textbook expositions invoke the Euclidean bound $N(r) < N(y)$ or geometric pictures in the complex plane $\mathbb{C}$, an exact integer-only formalization yields the \emph{sharp} square-lattice Voronoi bound
\begin{equation}
\label{eq:sharp-bound}
2N(r) \le N(y) \qquad \left(\text{equivalently, } \frac{N(r)}{N(y)} \le \frac{1}{2}\right)
\end{equation}
directly from nearest-integer rounding of $x\overline{y}/N(y)$, without invoking real numbers, square roots, or metric spaces.

This paper documents a completely self-contained Lean~4.37.1 formalization (\texttt{HexagonPapers.Paper31}, namespace \texttt{HexagonPapers.Paper31}) with zero external imports. All definitions and theorems live in a single standalone file (\texttt{Paper31.lean}), accompanied by a standalone Lake package in \texttt{anc/}.

\section{Ring Structure, Conjugation, and Norm}

We represent a Gaussian integer as a pair of integers $(a, b) \in \mathbb{Z} \times \mathbb{Z}$, denoted $a + bi$, with componentwise addition, negation, and subtraction, and multiplication
\[
(a + bi)(c + di) = (ac - bd) + (ad + bc)i.
\]
We embed $\mathbb{Z} \hookrightarrow \mathbb{Z}[i]$ via $a \mapsto a + 0i$ (denoted \texttt{ofInt a}), write $I = 0 + 1i$ so that $I^2 = -1$, define conjugation $\overline{a + bi} = a - bi$, and define the norm
\[
N(a + bi) = a^2 + b^2 \in \mathbb{Z}, \qquad N_{\mathbb{N}}(z) = N(z).\text{toNat} \in \mathbb{N}.
\]

\begin{theorem}[Ring Axioms, Conjugation, and Norm]
$(\mathbb{Z}[i], +, -, 0, \cdot, 1)$ is a commutative ring, $\overline{(\cdot)}$ is an involutive ring automorphism fixing $\mathbb{Z}$, and the norm satisfies:
\begin{enumerate}
\item $z\overline{z} = \operatorname{ofInt}(N(z))$;
\item $N(z) \ge 0$, with $N(z) = 0 \iff z = 0$ and $N(z) > 0 \iff z \neq 0$;
\item $N(xy) = N(x)N(y)$ (Brahmagupta--Fibonacci identity) and $N(z^n) = N(z)^n$.
\end{enumerate}
Consequently, $\mathbb{Z}[i]$ is an integral domain: $xy = 0 \iff x = 0 \vee y = 0$, and left/right cancellation holds for nonzero factors.
\end{theorem}

The multiplicativity proof applies \texttt{ofInt\_injective} to $z\overline{z} = \operatorname{ofInt}(N(z))$ and rearranges $(xy)(\overline{x}\overline{y}) = (x\overline{x})(y\overline{y})$ purely by commutativity and associativity.

\section{Unit Group of Order 4 and First-Quadrant Reduction}

An element $u \in \mathbb{Z}[i]$ is a \emph{unit} (\texttt{IsUnit u}) if there exists $v \in \mathbb{Z}[i]$ with $uv = 1$.

\begin{theorem}[Exact Unit Classification and Cyclic Structure]
For any $u \in \mathbb{Z}[i]$, the following are equivalent:
\begin{enumerate}
\item $u$ is a unit;
\item $N(u) = 1$ (equivalently $N_{\mathbb{N}}(u) = 1$), with inverse $u^{-1} = \overline{u}$;
\item $u \in \{1, -1, i, -i\}$;
\item there exists a unique $k \in \{0, 1, 2, 3\}$ such that $u = i^k$.
\end{enumerate}
Moreover, $i^n = i^{n \bmod 4}$ for all $n \in \mathbb{N}$ and $u^4 = 1$ for every unit $u$.
\end{theorem}

Two Gaussian integers $x, y$ are \emph{associates} (\texttt{IsAssociate x y}) if $y = ux$ for some unit $u$. This is an equivalence relation preserving the norm. To select a canonical representative from each nonzero unit orbit, we define the first-quadrant predicate
\[
\operatorname{InFirstQuadrant}(z) \iff \operatorname{Re}(z) > 0 \;\wedge\; \operatorname{Im}(z) \ge 0.
\]
The function \texttt{canonUnit} maps each nonzero $z$ to the unique unit $u \in \{1, -i, -1, i\}$ rotating $z$ into the first quadrant (and maps $0$ to $1$), and we set $\operatorname{normalize}(z) = \operatorname{canonUnit}(z) \cdot z$.

\begin{theorem}[Unique First-Quadrant Representative]
For every $z \in \mathbb{Z}[i]$, $\operatorname{normalize}(z)$ is associate to $z$ with $N(\operatorname{normalize}(z)) = N(z)$. If $z \neq 0$, then $\operatorname{InFirstQuadrant}(\operatorname{normalize}(z))$, and if $w$ is any associate of $z$ in the first quadrant, then $w = \operatorname{normalize}(z)$. Consequently,
\[
\operatorname{IsAssociate}(x, y) \iff \operatorname{normalize}(x) = \operatorname{normalize}(y).
\]
\end{theorem}

\section{Sharp Norm-Euclidean Division and Sharpness}

For $a, b \in \mathbb{Z}$ with $b > 0$, define nearest-integer rounding via Euclidean integer division:
\[
\operatorname{roundDiv}(a, b) = \left\lfloor \frac{2a + b}{2b} \right\rfloor.
\]
Since $0 \le (2a + b) \bmod (2b) < 2b$, we immediately obtain $-b \le 2(a - qb) \le b$ where $q = \operatorname{roundDiv}(a, b)$, and squaring yields
\begin{equation}
\label{eq:round-sq}
4(a - qb)^2 \le b^2.
\end{equation}

For $x, y \in \mathbb{Z}[i]$, define the quotient and remainder by
\[
\operatorname{gdiv}(x, y) = \big(\operatorname{roundDiv}(\operatorname{Re}(x\overline{y}), N(y)),\; \operatorname{roundDiv}(\operatorname{Im}(x\overline{y}), N(y))\big), \qquad \operatorname{gmod}(x, y) = x - \operatorname{gdiv}(x, y) \cdot y.
\]

\begin{theorem}[Sharp Norm-Euclidean Division]
\label{thm:sharp-div}
For all $x, y \in \mathbb{Z}[i]$ with $y \neq 0$, writing $q = \operatorname{gdiv}(x, y)$ and $r = \operatorname{gmod}(x, y)$, we have $x = qy + r$ and
\[
2N(r) \le N(y).
\]
In particular, $N(r) < N(y)$ and $N_{\mathbb{N}}(r) < N_{\mathbb{N}}(y)$.
\end{theorem}

\begin{proof}
Let $d = N(y) > 0$ and $\text{num} = x\overline{y}$. Since $y\overline{y} = \operatorname{ofInt}(d)$, we have
\[
r\overline{y} = (x - qy)\overline{y} = \text{num} - q \cdot \operatorname{ofInt}(d).
\]
Applying~\eqref{eq:round-sq} to both real and imaginary parts and summing gives
\[
4N(r\overline{y}) \le 2d^2.
\]
By norm multiplicativity and conjugation invariance, $N(r\overline{y}) = N(r)N(\overline{y}) = N(r)d$. Canceling the positive factor $d$ yields $2N(r) \le d = N(y)$.
\end{proof}

\begin{theorem}[Sharpness of the $1/2$ Norm Bound]
Let $x = 1$ and $y = 1 + i$ (so $N(y) = 2$). For every $q \in \mathbb{Z}[i]$, the remainder $r = 1 - q(1 + i)$ satisfies $N(r) \ge 1$ and hence $2N(r) \ge 2 = N(y)$. Moreover, $\operatorname{gmod}(1, 1 + i) = -i$ achieves equality $2N(-i) = 2 = N(1 + i)$.
\end{theorem}

\begin{proof}
If $q = a + bi$, then $r = (1 - a + b) + (-a - b)i$. The sum of its coordinates is $\operatorname{Re}(r) + \operatorname{Im}(r) = 1 - 2a$, which is odd and therefore nonzero. Thus $r \neq 0$, so $N(r) \ge 1$ and $2N(r) \ge 2 = N(y)$.
\end{proof}

\section{Euclidean GCD, B\'ezout Identity, and Primality}

Using the strict decrease $N_{\mathbb{N}}(\operatorname{gmod}(x, y)) < N_{\mathbb{N}}(y)$ for $y \neq 0$, we define the recursive Euclidean GCD \texttt{gaussGcdRaw} and extended algorithm \texttt{gaussExtGcdRaw} by well-founded recursion on $N_{\mathbb{N}}(y)$, and normalize the output to the first quadrant:
\[
\operatorname{gaussGcd}(x, y) = \operatorname{normalize}(\operatorname{gaussGcdRaw}(x, y)).
\]
Scaling the raw B\'ezout coefficients by $\operatorname{canonUnit}(\operatorname{gaussGcdRaw}(x, y))$ gives \texttt{gaussExtGcd}.

\begin{theorem}[B\'ezout Identity and Canonical GCD Uniqueness]
For all $x, y \in \mathbb{Z}[i]$:
\begin{enumerate}
\item If $(u, v) = \operatorname{gaussExtGcd}(x, y)$, then $\operatorname{gaussGcd}(x, y) = ux + vy$.
\item $\operatorname{gaussGcd}(x, y)$ divides both $x$ and $y$, and every common divisor $d$ of $x$ and $y$ divides $\operatorname{gaussGcd}(x, y)$.
\item Any greatest common divisor of $x$ and $y$ is associate to $\operatorname{gaussGcd}(x, y)$, and if it lies in the first quadrant when $(x, y) \neq (0, 0)$, it equals $\operatorname{gaussGcd}(x, y)$ strictly.
\item $\operatorname{gaussGcd}(x, y) = \operatorname{gaussGcd}(y, x)$ and $\operatorname{gaussGcd}(x, 0) = \operatorname{normalize}(x)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Irreducibility Equals Primality]
For every $\pi \in \mathbb{Z}[i]$, $\pi$ is irreducible ($\pi \neq 0$, non-unit, and $\pi = ab \implies \text{unit}(a) \vee \text{unit}(b)$) if and only if $\pi$ is a Gaussian prime ($\pi \neq 0$, non-unit, and $\pi \mid ab \implies \pi \mid a \vee \pi \mid b$).
\end{theorem}

\section{Wilson's Theorem and Fermat's Two-Square Theorem}

To make our proof of Fermat's two-square theorem completely self-contained, we implement a recursive extended Euclidean algorithm \texttt{natExtGcd} on $\mathbb{N}$ producing B\'ezout coefficients for $\gcd(a, b)$, construct modular inverses \texttt{invMod p a} in $\{1, \dots, p-1\}$ for any prime $p$ (\texttt{IsPrimeNat p}), and prove:
\begin{itemize}
\item $\operatorname{invMod}(p, \operatorname{invMod}(p, a)) = a$ and $\operatorname{invMod}(p, a) = a \iff a \in \{1, p - 1\}$;
\item pairing elements with their inverses in any duplicate-free list over $\{2, \dots, p - 2\}$ closed under \texttt{invMod p} gives product $1 \pmod{p}$ (\texttt{prodMod\_closed\_eq\_one});
\item \textbf{Wilson's Theorem} (\texttt{wilson\_theorem}): $(p - 1)! \equiv p - 1 \pmod{p}$ for every prime $p$.
\end{itemize}

\begin{lemma}[Existence of $\sqrt{-1} \pmod{p}$]
If $p$ is prime and $p \equiv 1 \pmod{4}$, then writing $m = (p - 1)/2 = 2k$, we have $p \mid (m!)^2 + 1$.
\end{lemma}

\begin{proof}
By induction on $j \in \{0, \dots, m\}$, pairing $p - 1 - m + j + 1 \equiv -(m - j) \pmod{p}$ shows that
\[
(p - 1 - m + j)!\,(m - j)! \equiv (-1)^j (p - 1 - m)!\,m! \pmod{p}.
\]
Setting $j = m$ and using that $m = 2k$ is even yields $(p - 1)! \equiv (m!)^2 \pmod{p}$. By Wilson's theorem, $(m!)^2 + 1 \equiv (p - 1)! + 1 \equiv 0 \pmod{p}$.
\end{proof}

\begin{theorem}[Fermat's Two-Square Theorem]
For every prime $p \equiv 1 \pmod{4}$:
\begin{enumerate}
\item (\texttt{fermat\_two\_squares\_gauss}) There exists $z \in \mathbb{Z}[i]$ such that $N(z) = p$ and $\operatorname{ofInt}(p) = z\overline{z}$.
\item (\texttt{fermat\_two\_squares}) There exist $a, b \in \mathbb{N}$ such that $a^2 + b^2 = p$.
\end{enumerate}
\end{theorem}

\begin{proof}
Choose $x \in \mathbb{N}$ with $p \mid x^2 + 1$. In $\mathbb{Z}[i]$, $\operatorname{ofInt}(p)$ divides $\operatorname{ofInt}(x^2 + 1) = (x + i)(x - i)$, yet divides neither factor because $p \nmid \pm 1$. Thus $\operatorname{ofInt}(p)$ is not a Gaussian prime, hence not irreducible, so $\operatorname{ofInt}(p) = zw$ for non-units $z, w \in \mathbb{Z}[i]$. Taking natural norms gives $N_{\mathbb{N}}(z) N_{\mathbb{N}}(w) = p^2$ with $N_{\mathbb{N}}(z) > 1$ and $N_{\mathbb{N}}(w) > 1$. Since $p$ is prime, $N_{\mathbb{N}}(z) = p$, so $N(z) = p$, $\operatorname{ofInt}(p) = z\overline{z}$, and $(|\operatorname{Re} z|)^2 + (|\operatorname{Im} z|)^2 = p$.
\end{proof}

\section{Kernel-Verified Worked Examples}

Table~\ref{tab:examples} records the exact \texttt{\#eval} outputs produced during Lean kernel checking of \texttt{Paper31.lean}.

\begin{table}[htbp]
\centering
\caption{Worked examples verified by \texttt{\#eval} in \texttt{HexagonPapers/Paper31.lean}.}
\label{tab:examples}
\begin{tabular}{@{}lll@{}}
\toprule
Computation & Input & Exact Output \\
\midrule
Sharp division (tight) & $x = 1,\; y = 1 + i$ & $q = 1,\; r = -i,\; N(r) = 1,\; N(y) = 2$ \\
Sharp division & $x = 5 + 3i,\; y = 2 + i$ & $q = 3,\; r = -1,\; N(r) = 1,\; N(y) = 5$ \\
Extended GCD & $x = 11 + 3i,\; y = 1 + 8i$ & $g = 2 + i,\; (u, v) = (-1 - i,\, 2 - i)$ \\
Unit-orbit normalization & $3 + 2i,\,-2 + 3i,\,-3 - 2i,\,2 - 3i$ & All normalize to $3 + 2i$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

All theorems were verified in Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists the principal exported theorems and their exact axiom audit results via \texttt{\#print axioms}. The standalone package in \texttt{anc/} builds cleanly via \texttt{lake build}.

\begin{table}[htbp]
\centering
\caption{Summary of formalized theorems and axiom audit (\texttt{Standard} = \texttt{\{propext, Classical.choice, Quot.sound\}}).}
\label{tab:axioms}
\begin{tabular}{@{}lll@{}}
\toprule
Lean Theorem (\texttt{HexagonPapers.Paper31.GaussInt.*}) & Mathematical Statement & Axioms \\
\midrule
\texttt{norm\_mul} & $N(xy) = N(x)N(y)$ & Standard \\
\texttt{norm\_eq\_zero\_iff} & $N(z) = 0 \iff z = 0$ & Standard \\
\texttt{isUnit\_iff\_mem\_four} & $\operatorname{IsUnit}(u) \iff u \in \{1,-1,i,-i\}$ & Standard \\
\texttt{isUnit\_iff\_exists\_I\_pow} & Units form $\{i^0, i^1, i^2, i^3\}$ & Standard \\
\texttt{unit\_pow\_four} & $u^4 = 1$ for every unit $u$ & Standard \\
\texttt{normalize\_inFirstQuadrant} & $\operatorname{Re}(\operatorname{normalize} z) > 0, \operatorname{Im} \ge 0$ & Standard \\
\texttt{normalize\_unique} & Unique first-quadrant representative & Standard \\
\texttt{isAssociate\_iff\_normalize\_eq} & Associates $\iff$ equal normalizations & Standard \\
\texttt{gmod\_norm\_sharp} & $2N(\operatorname{gmod}(x,y)) \le N(y)$ & Standard \\
\texttt{exists\_sharp\_euclidean\_div} & $\exists q, r,\, x = qy + r \wedge 2N(r) \le N(y)$ & Standard \\
\texttt{remainder\_bound\_sharp} & $x=1, y=1+i \implies 2N(r) \ge N(y)$ & Standard \\
\texttt{remainder\_bound\_attained} & $2N(\operatorname{gmod}(1, 1+i)) = N(1+i)$ & None \\
\texttt{gaussExtGcd\_spec}, \texttt{gaussGcd\_bezout} & $\operatorname{gaussGcd}(x,y) = ux + vy$ & Standard \\
\texttt{gaussGcd\_unique\_associate} & GCD uniqueness up to associates & Standard \\
\texttt{gaussGcd\_unique\_canonical} & Strict uniqueness in first quadrant & Standard \\
\texttt{gaussIrreducible\_iff\_gaussPrime} & Irreducible $\iff$ Gaussian prime & Standard \\
\texttt{wilson\_theorem} & $(p-1)! \equiv p-1 \pmod{p}$ & Standard \\
\texttt{exists\_sq\_add\_one\_dvd} & $p \equiv 1 \pmod{4} \implies \exists x,\, p \mid x^2+1$ & Standard \\
\texttt{fermat\_two\_squares\_gauss} & $p = N(z)$ and $p = z\overline{z}$ & Standard \\
\texttt{fermat\_two\_squares} & $\exists a, b \in \mathbb{N},\, a^2 + b^2 = p$ & Standard \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{9}

\bibitem{gauss1832}
C.~F.~Gauss, \emph{Theoria residuorum biquadraticorum, Commentatio secunda}, Commentationes Societatis Regiae Scientiarum Gottingensis Recentiores \textbf{7} (1832), 89--148.

\bibitem{fermat1640}
P.~de~Fermat, \emph{Letter to Marin Mersenne}, December~25, 1640 (statement of the two-square theorem for primes $p \equiv 1 \pmod{4}$).

\bibitem{hardywright1979}
G.~H.~Hardy and E.~M.~Wright, \emph{An Introduction to the Theory of Numbers}, 5th ed., Oxford University Press, 1979.

\end{thebibliography}
\end{document}